\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Asymptotic diameter saturation for equilateral polygons},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Var}{var}
\DeclareMathOperator{\supp}{supp}
\newcommand{\B}{\mathbb B}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\evec}[1]{e^{(#1)}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Asymptotic diameter saturation\\for equilateral polygons}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(E_n\) be the supremal perimeter of a convex equilateral \(n\)-gon
of diameter one, and let \(D_n\) be the corresponding supremum when at
least \(n-2\) vertex pairs must realize the diameter. For all sufficiently
large powers of two we prove
\[
  0\le E_n-D_n\le Cn^3(U_n-E_n)^2,
  \qquad U_n=2n\sin\frac{\pi}{2n}.
\]
The two deficits from Reinhardt's bound \(U_n\) are positive,
asymptotically equivalent and smaller than every fixed inverse power
of \(n\). For any sufficiently large integer \(n\), a polygon with
deficit \(\Delta\le\kappa n^{-3}\) admits an equilateral replacement
with at least \(n-2\) diameter pairs and perimeter loss at most
\(Cn^3\Delta^2\). We vary the vertex radii of the difference polygon
while keeping its edges equal. A uniform estimate for the differential of
the closure equation allows us to concentrate the radial deficit on
at most two antipodal pairs at quadratic cost in perimeter.
\end{abstract}

\section{Introduction}

How much perimeter can one retain if many pairs of vertices are required
to realize the diameter? For a convex polygon \(P\) of diameter one, write
\(L(P)\) for its perimeter and \(\nu(P)\) for the number of distinct
unordered pairs of vertices at distance one. Let \(\mathcal E_n\) be the
class of convex equilateral \(n\)-gons of diameter one, and set
\[
 E_n=\sup_{P\in\mathcal E_n} L(P),\qquad
 D_n=\sup_{\substack{P\in\mathcal E_n\\ \nu(P)\ge n-2}} L(P).
\]
We regard a polygon as the closed region bounded by its edges and
require nonempty interior. The diameter is the maximum distance between
two points of the region.

Reinhardt's perimeter bound \cite{Reinhardt} for convex \(n\)-gons of
diameter one is
\[
 U_n=2n\sin\frac{\pi}{2n}.
\]
When \(n\) has an odd divisor greater than one, an equilateral polygon
attains \(U_n\) with \(n\) diameter pairs. We recall the construction
in Remark~\ref{rem:odd}. For powers of two the obstruction to equality
is arithmetic. In this case even a small additive loss in perimeter
could dominate the entire deficit from \(U_n\). We compare the loss
from imposing \(\nu(P)\ge n-2\) with that deficit.

\begin{theorem}\label{thm:main}
There are absolute constants \(c,C>0\) such that, for every sufficiently
large \(n=2^k\),
\begin{equation}\label{eq:quadratic}
  0\le E_n-D_n\le Cn^3(U_n-E_n)^2.
\end{equation}
Furthermore, writing
\begin{equation}\label{eq:eta}
 \eta_n=\min_{\sigma\in\{-1,1\}^n}
 \left|\sum_{j=0}^{n-1}\sigma_j e^{\pi i j/n}\right|,
\end{equation}
we have
\begin{equation}\label{eq:comparison}
 0<c\,\frac{\eta_n}{n^2}\le U_n-E_n\le U_n-D_n
      \le C\,\frac{\eta_n}{n}.
\end{equation}
In particular,
\[
 \lim_{k\to\infty}\frac{U_{2^k}-D_{2^k}}{U_{2^k}-E_{2^k}}=1.
\]
\end{theorem}

The binary expansion of the exponents in a sign polynomial gives
\(\eta_{2^k}\le\pi^k2^{-k(k+1)/2}\). Thus the relative error in
the last limit is \(O(n^2\eta_n)\), which tends to zero faster than
any power of \(1/n\). The following result supplies the geometric
part of the comparison. It requires no optimality assumption on \(P\).

\begin{theorem}[Local replacement]\label{thm:local}
There are absolute constants \(\kappa,c,C>0\) such that for every
sufficiently large integer \(n\) the following holds. If
\(P\in\mathcal E_n\) and \(\Delta=U_n-L(P)\le\kappa n^{-3}\), then
\(\Delta\ge c\eta_n/n^2\), and there exists \(P'\in\mathcal E_n\) with
\begin{equation}\label{eq:replace}
 \nu(P')\ge n-2,\qquad L(P')\ge L(P)-Cn^3\Delta^2.
\end{equation}
\end{theorem}

\subsection*{Related work}
For polygons with arbitrary side lengths, Mulansky and
Potschka~\cite{MulanskyPotschka} developed a zonogon formulation of the
perimeter problem. Their discrete optimization asks for one root from
each antipodal pair of \(2n\)-th roots of unity with sum of least
modulus, precisely~\eqref{eq:eta}. Xue, Lian, Wang and
Zhang~\cite[Theorem~1.1]{XueEtAl} constructed polygons of dyadic order
with superpolynomially small perimeter deficit. Guo and
Luo~\cite{GuoLuo} determined the maximizers for \(n=16,32,64\) in
the unrestricted problem. A key step in their proof puts all vertices
of the difference polygon on the unit circle. The perturbations
in~\cite[Lemma~3.2]{GuoLuo} preserve signed closure but need not
preserve equality of the edge lengths.

For equilateral polygons, Bingane and Audet~\cite{BinganeAudet}
constructed a dyadic family with deficit of order \(n^{-4}\).
Ayala Hoffmann and Ayala Coppola~\cite{Ayala} certified strict local
maximality for several individual polygons, including examples of
the same order with different perimeters. Two recent studies use
radial displacements in the difference polygon. Wang's
report~\cite{Wang} gives a uniqueness proof at order \(16\) by
controlling the possible signs and exploiting the closure equation.
At order \(32\), Eriksson's working paper~\cite{Eriksson} reports
a unique maximizer up to congruence with just one antipodal pair
strictly inside the unit circle. Theorem~\ref{thm:local} treats all
sign choices arising in the stated perimeter range and gives a
uniform cost for imposing the diameter constraints.

\subsection*{The role of the two exceptional pairs}
The difference polygon \(P-P\) of a competitor in
Theorem~\ref{thm:local} has \(2n\) edges of equal length. Each antipodal
pair of its vertices on the unit circle gives a diameter pair of \(P\).
Let \(d_j\) be the inward displacement of the \(j\)-th pair from
the circle, and put \(t=\sum_j d_j\). We show that
\[
 t=O(n\Delta),\qquad
 \Delta=2\sin\frac{\pi}{2n}\,t+O(nt^2).
\]
Thus the first variation of perimeter depends only on the sum of the
displacements. The distribution of that sum is constrained by a
planar equation \(F(d)=0\) expressing closure of the signed edges.

Write \(A=DF(0)\) and let \(K\) be the convex hull of its columns.
The possible linear corrections \(Ad\) at fixed total displacement
\(t\) fill \(tK\). The main geometric estimate, Lemma~\ref{lem:disk},
places a disk of radius \(1/(2n)\) about the origin in \(K\) whenever
\(|F(0)|\le1/4\). For \(t>0\) every point of \(tK\) then lies in a triangle with vertices
at the origin and two adjacent vertices of \(tK\). This gives a
continuous choice of displacements with at most two nonzero entries
and sum at most \(t\). In Lemma~\ref{lem:closure} we enlarge \(t\)
by \(O(n^2t^2)\) and use a planar fixed point argument to correct
the nonlinear error while retaining this support bound. The resulting
perimeter cost is \(O(nt^2)=O(n^3\Delta^2)\). The same construction
applied to a sign choice attaining \(\eta_n\) supplies the initial
polygon needed for Theorem~\ref{thm:main}.

\section{Localization of the difference polygon}\label{sec:localize}

Identify the Euclidean plane with \(\C\), equipped with the real inner
product \(\ip{u}{v}=\operatorname{Re}(\overline u v)\). Write \(\B\)
for its closed unit disk. Throughout the proof we use
\[
 \theta=\frac{\pi}{n},\qquad q=e^{i\theta},\qquad
 a=2\sin\frac{\theta}{2},\qquad b=\cos\frac{\theta}{2}.
\]
In particular \(U_n=na\) and \(2/n\le a\le\pi/n\).
All implicit constants are absolute and uniform in the signs. We
take \(n\) sufficiently large whenever an estimate requires it.

For \(P\in\mathcal E_n\), the difference polygon
\(Q=P-P=\{x-y:x,y\in P\}\) is centrally symmetric about the origin,
contains the origin in its interior and has maximum radius one. If
\(p_i\) are the vertices of \(P\), then
\[
 Q=\conv\{p_i-p_j:i,j\}.
\]
Indeed, the difference of two convex combinations of the \(p_i\)
is a convex combination of their differences, with coefficients
given by products. Hence each vertex of \(Q\) is a vertex difference.
In fact, the antipodal pairs of unit vertices of \(Q\) correspond
bijectively to the diameter pairs of \(P\). Every unit difference
is exposed in \(Q\) by its own direction, since \(Q\subseteq\B\).
Moreover, if \(x-y=x'-y'=u\) with \(|u|=1\), then both \(x-y'\)
and \(x'-y\) lie in \(\B\) and their midpoint is \(u\). Strict convexity
of \(\B\) forces both to equal \(u\), so \(x=x'\) and \(y=y'\).
Passing to unordered pairs identifies \(u\) with \(-u\).

The counterclockwise edge list of \(Q\) is obtained by merging those
of \(P\) and \(-P\) in order of direction and adding vectors that point
in the same direction. To see this, maximize a linear functional on a
Minkowski sum. The two summands can be chosen independently, so the
exposed face is the sum of the two exposed faces. For a nonzero
functional these are points or segments, and two segments with the
same outer normal have the same oriented boundary direction. It follows
that \(Q\) has at most \(2n\) vertices and perimeter \(2L(P)\).
Equality in the vertex count requires all \(2n\) edge vectors to have
distinct directions. This also excludes any collinear subdivisions if they
are allowed in the definition of \(P\).

\begin{lemma}\label{lem:localize}
For \(P\in\mathcal E_n\) one has \(\Delta=U_n-L(P)\ge0\).
There are absolute constants \(c_0,C_0>0\) such that if
\(\Delta\le c_0n^{-3}\), then \(Q\) has \(2n\) vertices. In
counterclockwise order they satisfy \(z_{j+n}=-z_j\), and
\begin{equation}\label{eq:mass}
 d_j=1-|z_j|\ge0,\qquad
 t=\sum_{j=0}^{n-1}d_j\le C_0 n\Delta.
\end{equation}
The edges \(w_j=z_{j+1}-z_j\) have length \(L(P)/n\), and there
are signs \(\sigma_j\in\{-1,1\}\) such that
\begin{equation}\label{eq:signed}
 \sum_{j=0}^{n-1}\sigma_jw_j=0.
\end{equation}
\end{lemma}

\begin{proof}
Initially write \(v_j\) for the vertices of \(Q\), with cyclic indices.
Let \(u_j\) be the unit direction of \(v_{j+1}-v_j\) and
\(\beta_j\) the exterior turn from \(u_{j-1}\) to \(u_j\). With
\(f(x)=2\sin(x/2)\), summation by parts gives
\[
 2L(P)=\sum_j\ip{v_j}{u_{j-1}-u_j}
 \le\sum_j |v_j| f(\beta_j).
\]
Pad the list of turns with zeros to length \(2n\). Its sum is \(2\pi\),
so its mean is \(\theta\). The error from the tangent line
\[
 g(x)=f(\theta)+f'(\theta)(x-\theta)-f(x)
\]
is nonnegative on \([0,\pi]\) by concavity. We obtain
\begin{equation}\label{eq:gap}
 2\Delta\ge
 \sum_{\text{padded list}} g(\beta_j)
 +\sum_{\text{vertices of }Q}(1-|v_j|)f(\beta_j)\ge0.
\end{equation}
If \(0\le x\le\theta/2\), then
\[
 g(x)=\int_x^\theta (s-x)(-f''(s))\,ds\ge c\theta^3.
\]
Indeed, on \([3\theta/4,\theta]\) we have \(s-x\ge\theta/4\) and
\(-f''(s)=\tfrac12\sin(s/2)\ge s/(2\pi)\).
For \(c_0\) small enough, \eqref{eq:gap} therefore excludes padding
and forces every turn to exceed \(\theta/2\). In particular
\(f(\beta_j)\ge c/n\).

Central inversion preserves cyclic order and is a fixed-point-free
involution on the vertices, hence shifts the list by \(n\).
The second sum in~\eqref{eq:gap} now gives~\eqref{eq:mass}.
By the edge rule each opposite pair of edges comes from one edge
of \(P\) and its negative. Equilaterality gives the common length,
and taking the member of each pair belonging to \(P\) gives
\eqref{eq:signed}.
\end{proof}

\section{Equal chords and signed closure}\label{sec:chords}

We now prescribe the vertex radii of a centrally symmetric polygon
and solve for its common chord length. For \(d\in\R^n\) put
\(s=\norm{d}\), \(S=\sum_{j=0}^{n-1}d_j\), and \(d_n=d_0\).
We allow signed displacements in order to differentiate at the
regular polygon. For \(h\in[a/2,3a/2]\) and \(u,v\) near zero set
\begin{equation}\label{eq:angle}
 \alpha(h,u,v)=2\arcsin
 \frac{\sqrt{h^2-(u-v)^2}}{2\sqrt{(1-u)(1-v)}}.
\end{equation}
This is the angle in \((0,\pi)\) subtended by a chord of length \(h\)
between radii \(1-u\) and \(1-v\), whenever the argument lies in
\((0,1)\). Indeed the squared chord length at angle \(\alpha\) is
\((u-v)^2+4(1-u)(1-v)\sin^2(\alpha/2)\).

\begin{lemma}\label{lem:taylor}
There are absolute constants \(\epsilon>0\) and \(M\ge1\) with the
following properties. For \(s\le\epsilon/n^2\) there is a unique
\(h=\ell(d)\in[a/2,3a/2]\) satisfying
\begin{equation}\label{eq:half}
 \sum_{j=0}^{n-1}\alpha(h,d_j,d_{j+1})=\pi.
\end{equation}
Write \(\alpha_j=\alpha(\ell(d),d_j,d_{j+1})\) and define
\begin{align*}
 z_j(d)&=(1-d_j)\exp\left(i\sum_{m=0}^{j-1}\alpha_m\right)
              &&(0\le j\le n),\\
 w_j(d)&=z_{j+1}(d)-z_j(d) &&(0\le j<n).
\end{align*}
Then \(z_n=-z_0\), \(|w_j|=\ell(d)\), and the list
\begin{equation}\label{eq:directions}
 w_0,\ldots,w_{n-1},-w_0,\ldots,-w_{n-1}
\end{equation}
is in strictly increasing cyclic order of direction.
For any signs \(\sigma\), let
\[
 F(d)=F_\sigma(d)=\sum_{j=0}^{n-1}\sigma_j w_j(d),\qquad
 F_0=F(0),\qquad A=DF(0).
\]
The maps \(\ell,F\) are smooth on the indicated ball. With \(A\)
the real differential and \(R(d)=F(d)-F_0-Ad\), we have
\begin{align}
 |U_n-n\ell(d)-aS|&\le Mn s^2, \label{eq:per}\\
 |Ad|&\le Ms,\qquad |R(d)|\le Mn s^2. \label{eq:remainder}
\end{align}
\end{lemma}

\begin{proof}
First suppose \(s\le n^{-2}\). On the chord interval and for
\(|u|,|v|\le n^{-2}\), the numerator in~\eqref{eq:angle} is
comparable to \(1/n\), and the argument of the arcsine lies in
\((0,1/2]\) for large \(n\). The derivative \(\partial_h\alpha\)
is at least \(1/2\), since
\(h/\sqrt{h^2-(u-v)^2}\ge1\). All second partial derivatives of
\(\alpha\) are \(O(n)\). In fact the quadratic form under the
square root has first derivatives \(O(1/n)\) and second derivatives
\(O(1)\), so its square root has first derivatives \(O(1)\) and
second derivatives \(O(n)\). The reciprocal denominator and the
arcsine have bounded derivatives through order two on these ranges.
Taylor expansion at \((a,0,0)\) gives
\begin{equation}\label{eq:expand}
 \alpha(h,u,v)=\theta+\frac{h-a}{b}+\frac{a}{2b}(u+v)
 +O\bigl(n((h-a)^2+u^2+v^2)\bigr).
\end{equation}

At \(h=a\) the left side of~\eqref{eq:half} differs from \(\pi\)
by \(O(s/n+ns^2)=O(s/n)\). Its derivative is at least \(n/2\)
throughout the interval. Since \(na/4\ge1/2\), the endpoint values
straddle \(\pi\) strictly. There is a unique solution, smooth in \(d\)
by the implicit function theorem, and \(|\ell-a|=O(s/n^2)\).
Summing~\eqref{eq:expand} at this solution gives total error
\(O(n^2(\ell-a)^2+n\sum_j d_j^2)=O(ns^2)\), whence
\[
 n(\ell-a)=-aS+O(ns^2).
\]
This proves~\eqref{eq:per}. Substituting back into~\eqref{eq:expand}
yields
\begin{align}
 \alpha_j-\theta&=B_j+\rho_j,\qquad
 B_j=\frac{a}{b}\left(\frac{d_j+d_{j+1}}{2}-\frac{S}{n}\right),
 \nonumber\\
 \sum_{j<n}|B_j|&=O(s/n),\qquad
 \sum_{j<n}|\rho_j|=O(ns^2). \label{eq:rho}
\end{align}
Here and below sums over \(j<n\) start at zero.

To control the effect of accumulating these angle errors, set
\[
 H_j=\sum_{m<j}B_m,\qquad
 \psi_j=\sum_{m<j}(\alpha_m-\theta),\qquad p_j=\psi_j-H_j.
\]
By~\eqref{eq:rho} both \(H_j\) and \(\psi_j\) are \(O(s/n)\), and
\(\max_j|p_j|\le\sum_{m<n}|\rho_m|\). Expanding the exponential gives
\begin{equation}\label{eq:vertices}
 z_j=q^j+Z_j+iq^jp_j+r_j,\qquad Z_j=q^j(-d_j+iH_j),
\end{equation}
where
\[
 |r_j|\le\tfrac12\psi_j^2+|d_j||\psi_j|,\qquad
 \sum_{j=0}^n|r_j|=O(s^2/n).
\]
The term \(iq^jp_j\) contains the cumulative nonlinear error. Since
\(F\) sums signed \emph{differences} of vertices, we can estimate its
contribution by total variation. For a sequence \(V_0,\ldots,V_n\)
write \(\Var(V)=\sum_{j<n}|V_{j+1}-V_j|\). We have
\begin{align*}
 \Var\bigl((q^jp_j)_{j=0}^n\bigr)
 &\le \sum_{j<n}|\rho_j|+na\max_j|p_j|=O(ns^2),\\
 \Var(Z)&\le 2s+\sum_{j<n}|B_j|+na\max_j|H_j|=O(s),\\
 \Var(r)&\le 2\sum_{j=0}^n|r_j|=O(s^2/n).
\end{align*}
Taking differences in~\eqref{eq:vertices} proves~\eqref{eq:remainder}
with
\[
 Ad=\sum_{j<n}\sigma_j(Z_{j+1}-Z_j).
\]
In particular the bound for \(R\) is uniform in \(\sigma\).

At \(d=0\) the edges are \(W_j=w_j(0)=(q-1)q^j\).
The same variation estimates give \(|w_j(d)-W_j|=O(s)\) for
every \(j\). As \(|W_j|=a\), the change of argument is \(O(ns)\).
Choose \(\epsilon\le1\) small enough that for \(s\le\epsilon/n^2\)
this change is at most \(\theta/4\). The directions of \(W_j\)
and their negatives are spaced by \(\theta\), giving the asserted
order. The endpoint and length identities follow
from~\eqref{eq:angle} and~\eqref{eq:half}.
\end{proof}

\subsection*{Identification and reconstruction}
Suppose Lemma~\ref{lem:localize} applies with \(t\le\epsilon/n^2\).
Rotate \(Q\) so that \(z_0\) is positive real. Its successive central
angles are in \((0,\pi)\) since the origin lies strictly to the left
of every oriented edge. Each ray from the origin meets the boundary
once, so by symmetry the angles on a half-boundary sum to \(\pi\).
The common chord length \(a-\Delta/n\) belongs to \([a/2,3a/2]\).
By uniqueness in~\eqref{eq:half}, the vertices coincide with \(z_j(d)\)
of Lemma~\ref{lem:taylor}, and~\eqref{eq:signed} becomes \(F(d)=0\).

\begin{proposition}\label{prop:reconstruct}
Suppose \(d\ge0\), \(\norm{d}\le\epsilon/n^2\) and \(F_\sigma(d)=0\).
If \(r=|\supp d|<n\), there is a polygon \(P'\in\mathcal E_n\)
of perimeter \(n\ell(d)\) with \(\nu(P')=n-r\).
\end{proposition}

\begin{proof}
Sort the vectors \(\sigma_j w_j(d)\) by polar direction and concatenate
them. The chain closes, all edges have the same length, and no two
are parallel by~\eqref{eq:directions}. Start with any edge and project
the remaining vectors in cyclic order onto its left normal. The
projections sum to zero and none vanishes. They are first positive and
then negative, so every proper nonempty partial sum is strictly positive.
Every vertex other than the two endpoints thus lies strictly to the
left of the chosen edge. Each edge is exposed in the convex hull, and
the chain bounds a convex polygon \(P'\) with all \(n\) vertices extreme.

By the edge rule of Section~\ref{sec:localize}, \(P'-P'\) has the
edge list~\eqref{eq:directions}. Its vertices are therefore
\[
 z_0(d),\ldots,z_{n-1}(d),-z_0(d),\ldots,-z_{n-1}(d)
\]
up to translation. Both lists are centered at zero, so the translation
vanishes. All radii are at most one, and \(n-r\) antipodal pairs have
radius one. This proves both the diameter assertion and the count of
diameter pairs.
\end{proof}

\begin{remark}\label{rem:odd}
For \(n=rm\) with \(m>1\) odd, take the coefficients of
\[
 \left(\sum_{j=0}^{r-1}X^j\right)\sum_{h=0}^{m-1}(-1)^h X^{rh}
\]
as the signs. The second factor vanishes at \(q\), since
\((-q^r)^m=1\) and \(-q^r\ne1\). Hence \(F_\sigma(0)=0\).
At \(d=0\) the reconstruction uses only the regular edge directions,
which are distinct for every \(n\ge3\). It gives perimeter \(U_n\)
and \(n\) diameter pairs, so \(D_n=E_n=U_n\) in these orders.
\end{remark}

\section{A disk in the convex hull of the derivatives}
\label{sec:disk}

Fix \(\sigma\) and retain \(F,F_0,A\) from Lemma~\ref{lem:taylor}.
Let \(\evec{j}\) be the \(j\)-th coordinate vector of \(\R^n\), and set
\[
 K=\conv\{A\evec{j}:0\le j<n\}.
\]
Thus \(tK=\{Ad:d\ge0,\ \norm{d}=t\}\) for \(t\ge0\).
The following estimate controls the increase in \(t\) needed to
absorb an error in the closure equation.

\begin{lemma}\label{lem:disk}
If \(|F_0|\le1/4\), then
\begin{equation}\label{eq:disk}
 \frac{1}{2n}\B\subseteq K.
\end{equation}
\end{lemma}

\begin{proof}
We first produce a signed radial variation by rotating one edge of
the regular half-boundary. A uniform contraction then makes the
variation nonnegative. Its effect on closure is small because the
regular signed sum \(F_0\) is small.

Write \(W_j=(q-1)q^j\). Fix \(p\in\{0,\ldots,n-1\}\) and
\(\lambda\in\{-1,1\}\). Set
\[
 V_p(x)=e^{i\lambda x}W_p,\qquad V_j(x)=W_j\quad(j\ne p).
\]
Choose the initial point so that the endpoints are opposite, namely
\[
 Y_j(x)=-\frac12\sum_{m<n}V_m(x)+\sum_{m<j}V_m(x)
 \qquad(0\le j\le n).
\]
Then \(Y_n=-Y_0\), \(Y_j(0)=q^j\), and
\[
 Y'_j(0)=\left(\one_{\{p<j\}}-\tfrac12\right)i\lambda W_p,
 \qquad |Y'_j(0)|=a/2.
\]
Let \(\gamma(x)\) be the continuous argument of \(Y_0(x)\) near
zero with \(\gamma(0)=0\), and set \(d_j(x)=1-|Y_j(x)|\) for \(j<n\).
Since all initial radii are one,
\begin{equation}\label{eq:variation}
 |\gamma'(0)|\le a/2,\qquad |d'_j(0)|\le a/2.
\end{equation}

For each fixed \(n\) and all sufficiently small \(x\), these signed
displacements lie in the domain of Lemma~\ref{lem:taylor}. The
consecutive central angles remain in \((0,\pi)\) and their sum remains
\(\pi\), by continuity and the opposite endpoints. All chords still
have length \(a\). Uniqueness in~\eqref{eq:half} therefore gives
\[
 z_j(d(x))=e^{-i\gamma(x)}Y_j(x),\qquad
 F(d(x))=e^{-i\gamma(x)}\sum_{j<n}\sigma_jV_j(x).
\]
Differentiating at zero yields
\[
 Ad'(0)=i\lambda\sigma_pW_p-i\gamma'(0)F_0.
\]
If \(\one\) denotes the all-ones vector, then
\(F(r\one)=(1-r)F_0\) for small \(r\), by scaling the regular polygon.
Thus \(A\one=-F_0\). By~\eqref{eq:variation} the vector
\(v=d'(0)+(a/2)\one\) satisfies
\begin{equation}\label{eq:positive}
 v\ge0,\qquad \norm{v}\le na,\qquad
 Av=i\lambda\sigma_pW_p-(a/2+i\gamma'(0))F_0.
\end{equation}

Given a unit vector \(u\), choose \(p,\lambda\) so that
\(i\lambda\sigma_p W_p\) makes angle at most \(\theta/2\) with \(u\).
This is possible since the \(2n\) directions are equally spaced.
Equation~\eqref{eq:positive} implies
\[
 \ip{u}{Av}\ge ab-a|F_0|\ge a/2.
\]
In particular \(v\ne0\), and \(Av/\norm{v}\in K\) has projection
at least \(1/(2n)\) on \(u\). This proves~\eqref{eq:disk} by
separation. Indeed, if \(x\notin K\) and \(y\in K\) is nearest to
\(x\), then \(\ip{x-y}{z-y}\le0\) for all \(z\in K\) by minimizing
along the segment from \(y\) to \(z\). In the direction of \(x-y\)
the projection of \(x\) thus exceeds every projection of \(K\).
\end{proof}

\section{Exact closure with two radial displacements}\label{sec:closure}

The linear approximation to closure places \(-F_0\) within distance
\(Mnt^2\) of \(tK\). We show that this condition suffices to solve
the full equation with only a second-order increase in the total
displacement.

\begin{lemma}\label{lem:closure}
Let \(M,\epsilon\) be as in Lemma~\ref{lem:taylor}. There is an
absolute \(\delta>0\) such that if \(|F_0|\le1/4\),
\(0\le t\le\delta/n^2\) and
\begin{equation}\label{eq:approx}
 -F_0\in tK+Mnt^2\B,
\end{equation}
then there exists \(\widehat d\ge0\) with
\begin{align}
 F(\widehat d)&=0,\qquad |\supp\widehat d|\le2,\nonumber\\
 \norm{\widehat d}&\le T:=t+10Mn^2t^2\le\epsilon/n^2,
 \label{eq:budget}\\
 U_n-n\ell(\widehat d)&\le at+(10\pi+4)Mnt^2.
 \label{eq:cost}
\end{align}
\end{lemma}

\begin{proof}
Choose \(\delta>0\) with \(10M\delta\le1\) and \(2\delta\le\epsilon\).
Then \(T\le2t\le\epsilon/n^2\). For \(t=0\),
\eqref{eq:approx} gives \(F_0=0\) and we take \(\widehat d=0\).
Suppose \(t>0\). By Lemma~\ref{lem:disk}, zero lies in the interior
of \(K\). For each vertex \(v\) of \(K\) choose once and for all an
index \(j(v)\) with \(A\evec{j(v)}=v\).

Triangulate \(TK\) by joining zero to its vertices. Define
\(H:TK\to\R^n\) by affine interpolation on each triangle, with
\(H(0)=0\) and \(H(Tv)=T\evec{j(v)}\). More explicitly, for adjacent
vertices \(v,w\) of \(K\) put
\[
 H\bigl(T(\lambda v+\mu w)\bigr)
   =T\bigl(\lambda\evec{j(v)}+\mu\evec{j(w)}\bigr),
 \qquad \lambda,\mu\ge0,\quad\lambda+\mu\le1.
\]
The formulas agree on shared radii, hence \(H\) is continuous.
For every \(x\in TK\) we have
\begin{equation}\label{eq:lift}
 AH(x)=x,\qquad H(x)\ge0,\qquad
 \norm{H(x)}\le T,\qquad |\supp H(x)|\le2.
\end{equation}
Allowing the sum of the coordinates to be less than \(T\) is what
permits the value zero at the common vertex of all the triangles.

Consider \(G(x)=-F_0-R(H(x))\). By~\eqref{eq:remainder}
we have \(|R(H(x))|\le MnT^2\le4Mnt^2\). Thus~\eqref{eq:approx}
and~\eqref{eq:disk} give
\begin{equation}\label{eq:self}
 G(x)\in tK+5Mnt^2\B
 \subseteq tK+(T-t)K=TK.
\end{equation}
Here \((T-t)/(2n)=5Mnt^2\), and the last equality uses convexity.
The planar Brouwer fixed point theorem applies to this continuous
self-map of the compact convex polygon \(TK\). At a fixed point \(x\),
the vector \(\widehat d=H(x)\) satisfies~\eqref{eq:budget} and
\[
 F(\widehat d)=F_0+x+R(H(x))=0
\]
by~\eqref{eq:lift}. Finally~\eqref{eq:per} gives
\[
 U_n-n\ell(\widehat d)\le aT+MnT^2
      \le at+(10\pi+4)Mnt^2,
\]
as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Choose \(\kappa>0\) so that \(\kappa\le c_0\) and
\(C_0\kappa\le\delta\). Let \(P\in\mathcal E_n\) have
\(\Delta\le\kappa n^{-3}\). Lemma~\ref{lem:localize} and the
identification in Section~\ref{sec:chords} give signs and \(d\ge0\)
such that
\[
 F(d)=0,\qquad t=\norm{d}\le C_0n\Delta\le\delta/n^2,\qquad
 L(P)=n\ell(d).
\]
Since \(F_0=(q-1)\sum_{j<n}\sigma_jq^j\), it follows
from~\eqref{eq:remainder} that
\[
 a\eta_n\le |F_0|\le Mt+Mnt^2\le2Mt\le1/4
\]
for large \(n\). In particular \(2\eta_n/n\le2MC_0n\Delta\),
which proves the lower bound for \(\Delta\).

We have \(-F_0=Ad+R(d)\), where \(Ad\in tK\) by nonnegativity
of \(d\). Thus~\eqref{eq:approx} holds. Apply Lemma~\ref{lem:closure}
and reconstruct \(P'\) from \(\widehat d\) by
Proposition~\ref{prop:reconstruct}. We obtain \(\nu(P')\ge n-2\).
Comparing~\eqref{eq:cost} for \(\widehat d\) with~\eqref{eq:per}
for \(d\) yields
\begin{align*}
 U_n-L(P')&\le at+(10\pi+4)Mnt^2\\
           &\le \Delta+(10\pi+5)Mnt^2\\
           &\le \Delta+(10\pi+5)MC_0^2 n^3\Delta^2.
\end{align*}
This is~\eqref{eq:replace}.
\end{proof}

\section{Dyadic orders}\label{sec:dyadic}

It remains to put the supremal perimeter in the range of
Theorem~\ref{thm:local}. The disk estimate allows us to start directly
from the regular polygon, even when its signed edge sum is nonzero.

\begin{lemma}\label{lem:binary}
For \(n=2^k\) one has
\begin{equation}\label{eq:binary}
 0<\eta_n\le\pi^k2^{-k(k+1)/2}
 =\exp\left(-\frac{(\log n)^2}{2\log 2}+O(\log n)\right).
\end{equation}
\end{lemma}

\begin{proof}
The polynomial \(X^n+1\) is irreducible over \(\mathbb Q\).
Indeed, repeated squaring modulo two gives
\((X+1)^n+1\equiv X^n\pmod{2}\), and the constant term of
\((X+1)^n+1\) is \(2\). Eisenstein's criterion at \(2\) applies
after this translation. Thus \(q\) has degree \(n\) over
\(\mathbb Q\), so no sign polynomial in~\eqref{eq:eta} vanishes at
\(q\). The minimum is over a finite set.

By uniqueness of binary expansions the polynomial
\[
 \prod_{r=0}^{k-1}(1-X^{2^r})
\]
has a coefficient in \(\{-1,1\}\) in every degree from zero to \(n-1\).
Evaluating at \(q\) and using \(|1-e^{ix}|\le |x|\) gives
\[
 \eta_n\le\prod_{r=0}^{k-1}|1-q^{2^r}|
 \le\prod_{r=0}^{k-1}\frac{\pi 2^r}{2^k}
 =\pi^k2^{-k(k+1)/2}.
\]
Substituting \(k=\log n/\log 2\) proves~\eqref{eq:binary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(n=2^k\) and choose signs attaining \(\eta_n\). Then
\(|F_0|=a\eta_n\). Set
\[
 t=2n|F_0|\le2\pi\eta_n.
\]
By Lemma~\ref{lem:binary}, for all sufficiently large dyadic \(n\)
we have \(|F_0|\le1/4\) and \(t\le\delta/n^2\). By~\eqref{eq:disk},
\(-F_0\in tK\), so Lemma~\ref{lem:closure} applies. Reconstructing
as in Proposition~\ref{prop:reconstruct} and using \(n^2t\le\delta\)
gives
\begin{equation}\label{eq:start}
 0\le U_n-E_n\le U_n-D_n\le at+C nt^2
       \le C'\frac{\eta_n}{n}.
\end{equation}
In particular \(\Delta_*:=U_n-E_n=o(n^{-3})\).

Fix a dyadic \(n\) large enough that
\(\Delta_*<\kappa n^{-3}/2\) and Theorem~\ref{thm:local} applies.
Choose \(P_m\in\mathcal E_n\) with \(L(P_m)\to E_n\). For all
sufficiently large \(m\) we have
\(\Delta_m:=U_n-L(P_m)\le\kappa n^{-3}\). The replacements \(P'_m\)
given by Theorem~\ref{thm:local} satisfy \(L(P'_m)\le D_n\), so
\[
 c\,\frac{\eta_n}{n^2}\le\Delta_m,\qquad
 U_n-D_n\le U_n-L(P'_m)\le\Delta_m+Cn^3\Delta_m^2.
\]
Letting \(m\to\infty\) at this fixed \(n\) gives the lower bound
in~\eqref{eq:comparison}. Subtracting \(\Delta_*\) from the limiting
perimeter inequality proves~\eqref{eq:quadratic}, since \(D_n\le E_n\).
This passage uses only the definitions of the suprema.

Finally \(\Delta_*>0\) by Lemma~\ref{lem:binary} and
\eqref{eq:comparison}. Dividing~\eqref{eq:quadratic} by \(\Delta_*\)
and using~\eqref{eq:start}, we obtain
\[
 0\le\frac{U_n-D_n}{U_n-E_n}-1
   \le Cn^3\Delta_*\le C'' n^2\eta_n\longrightarrow0
\]
as \(n\) tends to infinity through powers of two.
\end{proof}

\section{Further questions}

The replacement theorem leaves open whether \(D_n=E_n\) for all
sufficiently large dyadic \(n\). The proof incurs a loss in
\eqref{eq:self} because it allows the nonlinear remainder to point
in any direction. Exact equality would follow if, for a maximizing
sequence, one could redistribute the radial displacements onto at
most two pairs while preserving both signed closure and the common
chord length.

A second question concerns the factor of \(n\) between the bounds
in~\eqref{eq:comparison}. The lower bound uses the uniform upper
bound on the lengths of the columns of \(A\). The upper bound uses
the radius of a disk contained in \(K\). For a specific choice of signs,
the least \(t\) solving the linearized problem is
\(\inf\{t\ge0:-F_0\in tK\}\). Estimating the extent of \(K\) in
the direction of \(-F_0\) for signs with small \(|F_0|\) could sharpen
the comparison with \(\eta_n\).

\bibliographystyle{plain}
\bibliography{refs}

@article{Reinhardt,
  author  = {Reinhardt, Karl},
  title   = {{Extremale Polygone gegebenen Durchmessers}},
  journal = {Jahresber. Deutsch. Math.-Verein.},
  volume  = {31},
  year    = {1922},
  pages   = {251--270}
}

@article{BinganeAudet,
  author  = {Bingane, Christian and Audet, Charles},
  title   = {Tight bounds on the maximal perimeter of convex equilateral small polygons},
  journal = {Arch. Math. (Basel)},
  volume  = {119},
  number  = {3},
  pages   = {325--336},
  year    = {2022},
  doi     = {10.1007/s00013-022-01745-x}
}

@article{MulanskyPotschka,
  author  = {Mulansky, Bernd and Potschka, Andreas},
  title   = {A zonogon approach for computing small convex polygons of maximum perimeter},
  journal = {Math. Program.},
  volume  = {218},
  number  = {1--2},
  pages   = {563--589},
  year    = {2026},
  doi     = {10.1007/s10107-025-02244-x}
}

@misc{XueEtAl,
  author = {Xue, Fei and Lian, Yanlu and Wang, Jun and Zhang, Yuqin},
  title  = {A note on the maximal perimeter and maximal width of a convex small polygon},
  year   = {2021},
  howpublished = {\href{https://arxiv.org/abs/2108.13284}{arXiv:2108.13284}}
}

@misc{GuoLuo,
  author = {Guo, Jizhou and Luo, Yitao},
  title  = {{Reinhardt}'s maximum-perimeter polygon problem for {$n=16$, $32$, and $64$}},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2608.08001v3}{arXiv:2608.08001v3}}
}

@misc{Ayala,
  author = {Ayala Hoffmann, Jos{\'e} and Ayala Coppola, Tom{\'a}s},
  title  = {First order geometry of equilateral small polygons},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2611.23066}{arXiv:2611.23066}}
}

@misc{Wang,
  author = {Wang, Zhonghan},
  title  = {The maximum perimeter of a convex equilateral 16-gon of diameter at most one},
  year   = {2026},
  howpublished = {\href{https://github.com/Wangzhonghan311/reinhardt16/blob/5843daf6edfa39c8b808efa573f400c3ae302eb5/REPORT.md}{Project report, \texttt{reinhardt16}, commit \texttt{5843daf}}}
}

@misc{Eriksson,
  author = {Eriksson, Lluis},
  title  = {The minimum diameter of a convex equilateral 32-gon},
  year   = {2026},
  howpublished = {AIRR working paper \href{https://airr.science/papers/ARR-2026-4PJX52SSBK9X8B5N/}{ARR-2026-4PJX52SSBK9X8B5N}, version~1}
}
\end{document}